\documentclass[11pt]{amsart}
\usepackage[letterpaper,hmargin=1.05in,vmargin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,xcolor}
\definecolor{ink}{RGB}{23,61,104}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\ind}{\mathbf 1}
\title[Metric Poissonian pair correlation]{The sharp logarithmic exponent for metric Poissonian pair correlation}
\author{Mark Lewko}
\date{}
\hypersetup{pdfauthor={Mark Lewko},pdftitle={The sharp logarithmic exponent for metric Poissonian pair correlation}}
\begin{document}
\begin{abstract}
Let $A_N$ denote the first $N$ terms of a sequence of distinct integers.
We prove that if the additive energy of $A_N$ is
$O(N^3/(\log N)^{1+\varepsilon})$ for some $\varepsilon>0$, then
for almost every $\alpha$ the dilates $\alpha A_N$ modulo one have
Poissonian pair correlation. This proves a conjecture of Bloom and
Walker. The exponent $1$ is sharp, as is seen by taking the primes.
In estimating the variance, the main difficulty comes from
coincidences between fractions whose denominators are differences
of elements of $A_N$. We use the additive structure of the frequently
occurring differences to remove a small proportion of these fractions.
This reduces the variance estimate to a GCD sum in which the reduced
ratios involve only small primes.
\end{abstract}
\maketitle

\section{Introduction}

Let $(a_n)$ be a sequence of distinct integers and put $A_N=\{a_1,\ldots,a_N\}$.
For $s>0$ and $\alpha\in\T=\mathbb R/\Z$, write
\[
 R_N(s,\alpha)=\frac1N\#\{1\le i\ne j\le N:
 \|\alpha(a_i-a_j)\|\le s/N\},
\]
where $\|x\|$ is the distance to the nearest integer. We say that the sequence
is \emph{metric Poissonian} if, for almost every $\alpha$, we have
$R_N(s,\alpha)\to 2s$ for every $s>0$. The normalization is chosen so that
$2s$ is the limiting expected number of other points within distance
$s/N$ of a given point for $N$ independent uniform points on $\T$.

Rudnick and Sarnak~\cite{RS} proved that the sequence $a_n=n^d$
is metric Poissonian for each integer $d\ge2$. By contrast, the
sequence $a_n=n$ is not. Indeed for $0<s<1/2$ the set on which
$R_N(s,\alpha)>0$ has measure at most $2s$, by summing over the
$N-1$ positive differences. One way of distinguishing these examples
is to count how often the same difference occurs. For a finite set
$A$ of integers write $r_A(v)=\#\{(a,b)\in A^2:a-b=v\}$.
Its additive energy is
\[
 E(A)=\#\{(a,b,c,d)\in A^4:a+b=c+d\}=\sum_{v\in\Z}r_A(v)^2.
\]

For the first $N$ integers the energy is of order $N^3$. For the first
$N$ $d$th powers, $d\ge2$, it is $O_{d,\varepsilon}(N^{2+\varepsilon})$.
Indeed, if $m^d-n^d=v>0$, then $m-n$ divides $v$ and determines
$n$ uniquely. The latter estimate now follows from the divisor bound.

Aistleitner, Larcher and the author~\cite{ALL} proved that a power
saving over $N^3$ suffices for metric Poissonian pair correlation.
Bloom, Chow, Gafni and Walker~\cite{BCGW} obtained a logarithmic
saving criterion under an additional density assumption.
Bloom and Walker~\cite[Theorem~6]{BW} showed that
$E(A_N)\ll N^3/(\log N)^C$ suffices for some absolute $C$, without
any density assumption. Bera and Malavika~\cite[Theorem~1.1]{BM}
showed that one may take $C=14.71$ with leading constant one.
Bloom and Walker conjectured that every $C>1$ suffices.
We prove this conjecture.

\begin{theorem}\label{main}
Suppose that for some $\varepsilon>0$,
\[
 E(A_N)\ll \frac{N^3}{(\log N)^{1+\varepsilon}}.
\]
Then $(a_n)$ is metric Poissonian.
\end{theorem}

The primes have energy of order $N^3/\log N$ and Walker~\cite{Walker}
proved that they are not metric Poissonian (see also~\cite{BCGW}).
Thus the exponent of $\log N$ in Theorem~\ref{main} is sharp.
There are counterexamples with still smaller energy. Write
$\log_j x$ for the $j$-fold iterated natural logarithm. For every
fixed $k\ge1$, Lachmann and Technau~\cite[Corollary~1]{LT} constructed
a sequence which is not metric Poissonian and for which
\[
 E(A_N)\asymp \frac{N^3}{\log N\log_2 N\cdots\log_k N}.
\]
For these examples $\sum_N E(A_N)/N^4$ diverges. Aistleitner,
Lachmann and Technau~\cite{ALT} showed that this series can also
diverge for a metric Poissonian sequence. Whether convergence alone
suffices is a different question. Our argument gives the following
refinement of Theorem~\ref{main}.

\begin{theorem}\label{quant}
Suppose that for some $\varepsilon>0$,
\[
 E(A_N)\ll \frac{N^3}{\log N}
 \exp\!\left(-(2\sqrt 2+\varepsilon)
             \sqrt{\log_2 N\log_3 N}\right).
\]
Then $(a_n)$ is metric Poissonian.
\end{theorem}

The extra factor multiplying $N^3/\log N$ here is larger than
$(\log N)^{-\varepsilon}$ for every fixed $\varepsilon>0$ and all
sufficiently large $N$.

\subsection*{Outline of the proof}
Fix $s>0$, write $r=r_{A_N}$ and put
$B_v=\{\alpha\in\T:\|v\alpha\|\le s/N\}$. Then
\[
 R_N(s,\alpha)=\frac2N\sum_{v>0}r(v)\ind_{B_v}(\alpha).
\]
The mean is $2s(1-1/N)$. The diagonal terms in the second moment
contribute $O_s(E(A_N)/N^3)$. Under the hypothesis of
Theorem~\ref{main} this is summable along any geometric progression.
We would like a comparable estimate for the variance.

Each $B_v$ is a union of intervals about the fractions $a/v$.
As we will see, the pairs of intervals with distinct centers contribute
at most the square of the mean. The difficulty comes from the
coincidences $a/v=c/w$. Writing $v/w=u/t$ in lowest terms, the
contribution from these coincidences, summed over $v,w$, is
\[
 \frac{8s}{N^3}\sum_{v,w>0}\frac{r(v)r(w)}{\max(u,t)}.
\]
Thus even when $v$ and $w$ are very large, a small reduced ratio
can give a contribution comparable to that of a diagonal term.

We use an idea of Schmidt~\cite{Schmidt} which Bloom, Chow,
Gafni and Walker~\cite[Section~2]{BCGW} introduced in this problem.
We remove some of the intervals before estimating the variance.
For example, if a prime $p$ divides $u$, then $p$ must divide $a$.
Deleting the $1/p$ proportion of centers with $p\mid a$ therefore
eliminates all such coincidences at once. The problem is that
there is no bound in terms of $N$ on the number of primes dividing $v$.

The point of Lemma~\ref{divisor} is that we need consider very few of
these primes. We can restrict attention to differences which occur
frequently and to ratios with $\max(u,t)\le N^2$. For each such $v$
all the possible numerators $u$ divide a single integer $b_v$ with
$\log b_v\le(\log N)^{35}$. We can therefore afford to delete the
centers for every prime divisor of $b_v$ exceeding $(\log N)^{40}$.
The corresponding deletion at $w$ deals with $t$. This allows us to
use the random multiplicative function argument of Bloom and
Walker~\cite{BW} with an Euler product over small primes only.
For Theorem~\ref{main} a fixed moment of this product suffices.

\medskip
\noindent\textbf{Acknowledgments and AI usage.}
The results of this paper were obtained in the course of extensive discussions with OpenAI's ChatGPT. ChatGPT played a substantial role in developing the proofs, checking the arguments and examples, and drafting and revising the manuscript. The author takes responsibility for the contents of the paper.

\section{Divisors of popular differences}

Throughout the proof $A$ is a set of $N$ integers, $N$ is sufficiently large,
$L=\log N$ and $\ell=\log L$. We abbreviate $r_A(v)$ to $r(v)$. For $v,w\in\N$ write
$v/w=u/t$ in lowest terms, and let $H(v/w)=\max(u,t)$.
Set
\[
 \mathcal D=\{v\in\N:r(v)\ge N L^{-16}\}.
\]

\begin{lemma}\label{divisor}
For every $v\in\mathcal D$ there is a positive integer $b_v$ with
$\log b_v\le L^{35}$ such that
\[
 \frac v{(v,w)}\mid b_v
 \quad\text{whenever }w\in\mathcal D\text{ and }H(v/w)\le N^2.
\]
\end{lemma}

\begin{proof}
We first give the standard large spectrum argument of Chang \cite{Chang}
in the form needed here. Choose a maximal dissociated subset
$\{\lambda_1,\ldots,\lambda_d\}$ of $\mathcal D$, so that no nontrivial
linear combination with coefficients in $\{-1,0,1\}$ vanishes.
If $v$ is not one of the $\lambda_j$, any nontrivial signed
relation obtained by adjoining $v$ must involve $v$. Solving for
$v$ gives a signed sum of the $\lambda_j$. Thus for each
$v\in\mathcal D$ we may fix
$z_v\in\{-1,0,1\}^d$ with $v=z_v\cdot\lambda$, where
$\lambda=(\lambda_1,\ldots,\lambda_d)$.

To bound $d$, set $e(x)=\exp(2\pi i x)$, $\gamma=L^{-16}$, and write
\[
 F(x)=\frac1N\left|\sum_{a\in A}e(ax)\right|^2,
 \qquad
 P(x)=\prod_{j=1}^d\left(1+\frac\gamma2\cos(2\pi\lambda_jx)\right).
\]
Dissociativity gives $\int_{\T} P=1$, and orthogonality gives
$\int_{\T} F=1$.
The integral of $F(x)\cos(2\pi\lambda_jx)$ is at least $\gamma$.
Using $\log(1+t)\ge t-t^2$ for $|t|\le1/2$, Jensen's inequality
and the bound $F\le N$ give
\[
 \frac{d\gamma^2}{4}\le\int_{\T} F\log P
 \le \log\int_{\T} FP\le\log N .
\]
In particular $d\le4L^{33}$.

We now use these representations to obtain the divisibility
assertion. The coefficients $z_v$ need not be unique. What matters
is that we fix them before considering any ratios. The equality
$tv=uw$ need not imply $t z_v=u z_w$, but it does imply that the
difference of these two rows annihilates $\lambda$.

Take a basis over $\Q$ for the span of all the rows
\[
 t z_v-u z_w,\qquad v,w\in\mathcal D,\quad v/w=u/t,\quad
 (u,t)=1,\quad \max(u,t)\le N^2,
\]
and let $B$ be the matrix whose rows are this basis. Each row annihilates
$\lambda$. For fixed $v\in\mathcal D$, adjoining $z_v$ as the last row
therefore increases the rank by one, since $z_v\cdot\lambda=v\ne0$.
Choose a set of columns giving a nonzero maximal minor $D(z_v)$ in this
augmented matrix. Write $D(z)$ for the determinant on the same columns
with last row $z$. For this $v$ the choice of columns is fixed
independently of $w$. Since $D$ is linear in the last row and
vanishes on the row space of $B$, we have
\[
 tD(z_v)-uD(z_w)=D(tz_v-uz_w)=0
\]
for every indicated $w$. Thus $u\mid D(z_v)$. Taking $b_v=|D(z_v)|$ works for all $w$ simultaneously.
Expansion of the determinant gives
\[
 \log b_v\le\log(d!)+d\log(2N^2)\le L^{35}
\]
for sufficiently large $N$. If $B$ has no rows the same argument
just takes a nonzero coordinate of $z_v$.
\end{proof}

Only the divisibility conclusion will be used. In particular, we do not
replace the original differences in the pair correlation statistic.
We can also replace $b_v$ by $(b_v,v)$, so we assume $b_v\mid v$.

\section{Removing rational arcs}

Fix $s>0$ and put $\delta=s/N<1/4$. Let $B_v$ be the subset of $\T$
defined by $\|v\alpha\|\le\delta$. It consists of the disjoint arcs of
radius $\delta/v$ centered at $a/v$, $1\le a\le v$.
We use Lebesgue probability measure $\mu$ on $\T$.

\begin{lemma}\label{arcs}
For $v,w\ge1$, the total intersection measure of pairs of arcs from
$B_v,B_w$ with distinct centers is at most $4\delta^2$.
Pairs with equal centers contribute $2\delta/H(v/w)$.
\end{lemma}

\begin{proof}
Write $g=(v,w)$ and $h=vw/g$. The differences between centers run through
$j/h$ modulo one, $0\le j<h$, each with multiplicity $g$.
Indeed the map $(a,c)\mapsto a/v-c/w$ from
$\Z/v\Z\times\Z/w\Z$ to $\T$ has image generated by $1/h$
and kernel of order $vw/h=g$.
Let $K(x)$ be the length of the intersection of the real intervals of
radii $\delta/v,\delta/w$ centered at $0,x$, respectively. It is even,
decreasing for $x\ge0$ in the weak sense, and supported in $(-1/2,1/2)$.
The unequal centers contribute
\[
 2g\sum_{j\ge1}K(j/h)\le 2gh\int_0^\infty K(x)\,dx
 =gh\frac{4\delta^2}{vw}=4\delta^2.
\]
Equal centers contribute $gK(0)=2\delta g/\max(v,w)$.
\end{proof}

Call a positive integer $y$-smooth if all its prime factors are at most $y$,
with $1$ included. Put
\[
 y=L^{40},\qquad T=\lceil\exp(200\ell^2)\rceil.
\]
For the logarithmic exponent alone we will only need to remove
centers for which $(a,b_v)$ has a prime factor exceeding $y$.
To obtain Theorem~\ref{quant} we also remove those for which
$(a,b_v)>T$. Thus for $v\in\mathcal D$, retain the arc centered at $a/v$ precisely when
$(a,b_v)$ is $y$-smooth and at most $T$. Let $B_v^*$ be the union of
the retained arcs.

\begin{lemma}\label{trim}
Uniformly for $v\in\mathcal D$,
$\mu(B_v\setminus B_v^*)\ll\delta L^{-3}$.
If $v,w\in\mathcal D$ and $H(v/w)\le N^2$, a coincident center can remain
only if $u,t$ in the reduced expression $v/w=u/t$ are both $y$-smooth
and at most $T$.
\end{lemma}

\begin{proof}
By Lemma~\ref{divisor}, the proportion of discarded centers due to a prime
above $y$ is at most
\[
 \sum_{p\mid b_v,\ p>y}\frac1p\le\frac{\log b_v}{y\log 2}\ll L^{-5}.
\]
For the remaining discarded centers $m=(a,b_v)$ is a $y$-smooth
divisor of $v$ exceeding $T$. At most $v/m$ choices of $a$ give
any such $m$. Dropping the condition $m\mid v$ after this count and
taking $\sigma=1/\log y$, we bound the discarded proportion by
\[
 \sum_{\substack{m>T\\m\ \text{$y$-smooth}}}\frac1m
 \le T^{-\sigma}\prod_{p\le y}(1-p^{-1+\sigma})^{-1}
 \ll L^{-5}(\log y)^{O(1)}\ll L^{-3}.
\]
Here $p^\sigma\le e$ and we used Mertens' estimate
$\sum_{p\le y}p^{-1}=\log\log y+O(1)$.
Finally, if $a/v=c/w$ in $(0,1]$, then $u\mid a$ and $t\mid c$.
Lemma~\ref{divisor} gives $u\mid b_v$ and $t\mid b_w$, yielding the
second assertion.
\end{proof}

\section{An estimate for restricted ratios}

For $0\le f\le r$ on $\N$, put $Q(f)=\sum_{v\ge1} f(v)^2$ and
\[
 S_f(\rho)=\sum_{v/w=\rho} f(v)f(w)\qquad (\rho\in\Q_{>0}).
\]
We need the following localized form of the multiplicative energy
estimate of Roche-Newton and Rudnev~\cite{RR}. We follow the proof
using the Szemer\'edi--Trotter theorem due to Murphy, Roche-Newton
and Shkredov~\cite{MRS}, as given in~\cite[Section~3]{BW}.
The important point here is that the logarithm depends only on
the number of ratios under consideration.
For any finite nonempty set $\mathcal R\subset\Q_{>0}$,
\begin{equation}\label{local}
 \sum_{\rho\in\mathcal R} S_f(\rho)^2\ll N^6\log(2|\mathcal R|).
\end{equation}

To see this, first consider $m$ slopes. Their total $S_f$ is at most
the number of ordered pairs of distinct points of $A\times A$ determining
one of these slopes. Indeed, if $a-b=v$ and $c-d=w$, take the
points $(d,b)$ and $(c,a)$. On lines with fewer than $h$ points this number
is at most $mhN^2$. For $2\le h\le N$, the Szemer\'edi--Trotter theorem
\cite{ST} bounds the number of lines containing at least $h$ points by
$O(N^4/h^3+N^2/h)=O(N^4/h^3)$. Summing over dyadic ranges of the number
of points gives a bound $O(N^4/h)$ on the remaining pairs.
For $m\le N^2/4$ choose $h=\lceil N/\sqrt m\rceil$, and for larger $m$
use the trivial $N^4$ bound. Thus the sum over any $m$ slopes is
$O(N^3\sqrt m)$. The $j$-th largest value of $S_f$ is $O(N^3/\sqrt j)$,
which proves \eqref{local}.

For real $Y,Z\ge2$, define
\[
 \mathcal K(f;Y,Z)=\sum_{\substack{v,w\ge1,\ v/w=u/t,\ (u,t)=1\\
 u,t\le Y,\ u,t\ \text{$Z$-smooth}}}
 \frac{f(v)f(w)}{\max(u,t)}.
\]

\begin{lemma}\label{smoothbound}
With an absolute constant $C$, for every integer $k\ge2$,
\[
 \frac{\mathcal K(f;Y,Z)}{N^3}
 \ll \left(\frac{Q(f)}{N^3}\right)^{1-1/k}
       \big(k\log(2Y)\big)^{1/(2k)} (C\log Z)^{2k}.
\]
The implicit constant is independent of $k$.
\end{lemma}

\begin{proof}
We use a finite version of the random Euler product argument of
the author and Radziwi\l\l~\cite{LR} and Bloom and Walker~\cite{BW}.
The two parameters play different roles. Restricting the prime
factors to $Z$ bounds the moments of the product, while the cutoff
$Y$ limits the number of slopes needed in \eqref{local}.

Let $X(p)$ be independent random variables uniform on the unit circle,
one for each prime $p$. Extend $X$ completely multiplicatively
to positive rationals by setting $X(1)=1$ and $X(1/n)=\overline{X(n)}$.
Independence and unique factorization give
$\E X(\rho)\overline{X(\rho')}=\ind_{\rho=\rho'}$. Put
\[
 D=\sum_{v\ge1} f(v)X(v),\qquad
 P=\sum_{\substack{n\le Y\\n\ \text{$Z$-smooth}}}\frac{X(n)}{\sqrt n}.
\]
For any pair in $\mathcal K$, the terms $t$ and $u$ of $P$ contribute
$f(v)f(w)/\sqrt{ut}$ to $\E|PD|^2$, since $tv=uw$. All terms after
expectation are nonnegative and $\sqrt{ut}\le\max(u,t)$.
Since $\E|D|^2=Q(f)$, H\"older's inequality with respect to the
measure $|D|^2\,d\mathbb P$ gives
\begin{equation}\label{holder}
 \mathcal K(f;Y,Z)\le\E|PD|^2
 \le Q(f)^{1-1/k}\big(\E |P|^{2k}|D|^2\big)^{1/k}.
\end{equation}
In the expansion of $|P|^{2k}$, only characters $X(\rho)$ with
$H(\rho)\le Y^k$ occur. The coefficient of $X(\rho)$ in $|D|^2$ is
$S_f(\rho)=S_f(1/\rho)$. Thus in the expectation below we can
project $|D|^2$ onto the characters of height at most $Y^k$.
There are at most $Y^{2k}$ of these. By Cauchy--Schwarz,
orthogonality and \eqref{local},
\[
 \E |P|^{2k}|D|^2
 \le (\E|P|^{4k})^{1/2}
 \left(\sum_{H(\rho)\le Y^k} S_f(\rho)^2\right)^{1/2}
 \ll (\E|P|^{4k})^{1/2}N^3\sqrt{k\log(2Y)}.
\]

Write $d_j(n)$ for the number of ordered factorizations of $n$
into $j$ positive integers. We have $d_j(n)^2\le d_{j^2}(n)$.
Indeed two factorizations are the row and column products of some
$j\times j$ matrix of positive integers, obtained by distributing
the exponents of each prime with the prescribed row and column sums.
Each matrix determines its two factorizations. Consequently
\[
 \E|P|^{4k}
 \le\sum_{n\ \text{$Z$-smooth}}\frac{d_{2k}(n)^2}{n}
 \le\prod_{p\le Z}(1-1/p)^{-4k^2}
 \le(C\log Z)^{4k^2}
\]
by Mertens' estimate. Substitution in \eqref{holder} proves the lemma.
\end{proof}

\section{Proof of the theorems}

Take $A=A_N$. On positive differences put $f=r\ind_{\mathcal D}$
and $g=r-f$. Define
\[
 U=\frac2N\sum_{v\in\mathcal D} f(v)\ind_{B_v^*},\qquad
 V=\frac2N\sum_{v\ge1}g(v)\ind_{B_v},\qquad
 W=R_N(s,\cdot)-U-V.
\]
Here expectations and variances are with respect to $\alpha$.
Since $\sum_{v\ge1}r(v)=N(N-1)/2$, Lemma~\ref{trim} gives
\[
 W\ge0,\qquad \E W\ll_s L^{-3},\qquad
 \E R_N(s,\cdot)=2s(1-1/N).
\]

The quantity $W$ is the contribution we discarded. We need only
its first moment. We use the small measure of the discarded intervals
for each $v$ separately, without estimating the measure of their union
over $v$.
For the two remaining sums we claim that
\begin{align}
 \Var V&\ll_s N^{-3}\mathcal K(g;N^2,N^2)+N^{-1},\label{low}\\
 \Var U&\ll_s N^{-3}\mathcal K(f;T,y)+N^{-1}+L^{-3}.\label{high}
\end{align}
Indeed, in computing the second moments, pairs of arcs with distinct
centers contribute at most the square of the corresponding untrimmed
mean by Lemma~\ref{arcs}. For $V$ this cancels against the squared mean.
For $U$ the excess over $(\E U)^2$ is at most
$(\E U+\E W)^2-(\E U)^2\ll_s L^{-3}$.
Equal centers for ratios of height exceeding $N^2$ contribute at most
\[
 \frac{8s}{N^3}\,N^{-2}\left(\sum_{v\ge1}r(v)\right)^2\ll_s N^{-1}.
\]
The other equal centers give the displayed kernel bounds by
Lemmas~\ref{arcs} and \ref{trim}.

Since $Q(g)\le N L^{-16}\sum g(v)\le N^3 L^{-16}$, applying
Lemma~\ref{smoothbound} with $k=2$ to \eqref{low} gives
\[
 \Var V\ll_s L^{-8} L^{1/4} L^4+N^{-1}\ll_s L^{-3}.
\]
\subsection*{The logarithmic exponent}
First suppose that $E(A_N)\ll N^3 L^{-1-\varepsilon}$.
We may omit the cutoff $T$ in Lemma~\ref{trim} and use
$\mathcal K(f;N^2,y)$ in \eqref{high}. For any fixed $k\ge2$,
Lemma~\ref{smoothbound} and $Q(f)\le E(A_N)$ give
\[
 \Var U\ll_{s,k,\varepsilon}
 L^{-1-\varepsilon+(3/2+\varepsilon)/k}\ell^{2k}
 +L^{-3}+N^{-1}.
\]
Choose an integer $k>(3/2+\varepsilon)/\varepsilon$. Since $\ell=\log L$,
we obtain $\Var U\ll L^{-1-c}$ for some $c>0$ depending on
$\varepsilon$. This is the only place where we need the exponent
to exceed one.

\subsection*{The refinement}
We now retain the cutoff $T$. Put $h=\log\ell$ and $D_0=\sqrt{\ell h}$. Under the hypothesis of
Theorem~\ref{quant}, $Q(f)/N^3\le E(A_N)/N^3\ll
\exp(-\ell-(2\sqrt2+\varepsilon)D_0)$. Choose
$k=\lfloor\sqrt{\ell/(2h)}\rfloor$. Writing
$a=2\sqrt2+\varepsilon$, the logarithm of the upper bound in
Lemma~\ref{smoothbound} for $\mathcal K(f;T,y)/N^3$ is at most
\[
 -\ell-aD_0+\frac{\ell}{k}+\frac{aD_0}{k}
 +\frac{\log(k\log(2T))}{2k}+2k\log(C\log y)+O(1).
\]
Here $\log(C\log y)=h+O(1)$, so our choice of $k$ balances the
terms $\ell/k$ and $2kh$. Also $aD_0/k=O_\varepsilon(h)=o(D_0)$.
As $N\to\infty$ we have
\[
 \frac{\ell}{k}+2k\log(C\log y)
   =(2\sqrt2+o(1))D_0,\qquad
 \frac{\log(k\log(2T))}{2k}=o(D_0).
\]
Lemma~\ref{smoothbound} and \eqref{high} therefore imply
\[
 \Var U\ll_{s,\varepsilon} L^{-1}\exp(-\varepsilon D_0/2).
\]

\subsection*{Passage to almost every dilate}
For any fixed positive rational $\eta$, take $N_j=\lfloor e^{\eta j}\rfloor$,
omitting initial repetitions. Along this sequence the bounds for
$\Var U$, $\Var V$ and $\E W$ are summable, since
$\sum_{j\ge2} j^{-1}\exp(-c\sqrt{\log j})<\infty$ for $c>0$.
By Chebyshev's inequality for $U,V$, Markov's inequality for $W$
and the Borel--Cantelli lemma, almost surely $U-\E U$, $V-\E V$ and $W$ all tend to zero
along this sequence. Taking a countable intersection gives
$R_{N_j}(s,\alpha)\to2s$ simultaneously for positive rational $s,\eta$.

Fix such an $\alpha$ and any real $s>0$. For $N_j\le N<N_{j+1}$, monotonicity
of the unnormalized counts gives
\[
 \frac{N_j}{N_{j+1}}R_{N_j}(sN_j/N_{j+1},\alpha)
 \le R_N(s,\alpha)\le
 \frac{N_{j+1}}{N_j}R_{N_{j+1}}(sN_{j+1}/N_j,\alpha).
\]
Bound the window parameters from below and above by fixed rationals
$q_-<s e^{-\eta}$ and $q_+>s e^\eta$, respectively, for all large $j$.
Taking limits and then letting $q_-\uparrow s e^{-\eta}$ and
$q_+\downarrow s e^\eta$ yields
\[
 2s e^{-2\eta}\le\liminf_N R_N(s,\alpha)
 \le\limsup_N R_N(s,\alpha)\le 2s e^{2\eta}.
\]
Letting rational $\eta\downarrow0$ completes both proofs.

\end{document}